\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Generalized Feynman periods of wheels and Panzer's conjecture},
 pdfauthor={Christopher D. Long},pdfsubject={Feynman integrals and odd zeta values}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\dl}{\mathrm d\log}
\newcommand{\PP}{\widehat{\mathcal P}}
\newcommand{\LT}{\mathcal L}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Generalized Feynman periods of wheels\\[2pt] and Panzer's conjecture}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Panzer's conjecture that the convergent generalized Feynman
periods of the wheel with $n$ spokes in even dimensions span over
$\mathbb Q$ exactly the space generated by $1$ and the odd zeta values
from $\zeta(3)$ to $\zeta(2n-3)$. A cyclic change of variables gives two
convolutions whose Laplace transforms have poles related by reflection. The product of the convolutions is even after removal of an
exponential factor. This reduces each period
to a sum of values of an odd rational function and gives an explicit
evaluation by partial fractions. If the largest pole multiplicity of the first transform is $m$,
only odd zeta values of arguments at most $2m-3$ are needed. We also evaluate
a family of positive rational periods in dimension $2n$.
\end{abstract}

\section{The wheel conjecture}\label{sec:intro}
The wheel $W_n$ has a cycle of length $n\ge3$ and a central vertex
joined to each vertex of the cycle. Its familiar four-dimensional
period is $\binom{2n-2}{n-1}\zeta(2n-3)$ \cite{Bro}. Which other numbers occur when both the indices and the dimension vary?

Write $\Psi=\sum_T\prod_{e\notin T}\alpha_e$, where $T$ runs over
spanning trees of $W_n$. In dimension $2k$ take positive integers
$k,\nu_e$ with $\sum_e\nu_e=nk$. In the normalization of
\cite[eqs.~(6)--(7)]{Panzer} the integral is
\begin{equation}\label{int}
 I_\nu(W_n)=
 \int_{(0,\infty)^{2n-1}}
 \left.\frac{\prod_e\alpha_e^{\nu_e}}{\Psi^k}
 \right|_{\alpha_{e_*}=1}
 \prod_{e\ne e_*}\dl\alpha_e .
\end{equation}
The ratio is invariant under common rescaling. Changing the edge $e_*$
amounts to a change of logarithmic coordinates with absolute determinant
one. Let $\PP(W_n)$ be the rational span of all convergent integrals
\eqref{int}, with $k$ allowed to vary.

\begin{theorem}[Panzer's Conjecture 1]\label{main}
For every $n\ge3$,
\[
 \PP(W_n)=\Q\,1+\sum_{j=3}^{n}\Q\,\zeta(2j-3).
\]
\end{theorem}

The inclusion from right to left was already known by minor monotonicity
\cite[Example~4, eq.~(16)]{Panzer}. The problem is the reverse
inclusion in \cite[Conjecture~1, eq.~(20)]{Panzer}. It asks for a
linear expression in single odd zeta values with a specific upper
bound on their arguments. We make no claim of linear independence.

\paragraph{Idea of the proof.}
A cyclic factorization of the wheel determinant leaves two groups of
variables with the same product $e^{-t}$. After taking logarithms we
obtain two convolutions. The exponents in one are the reflections of
those in the other, so their product is an exponential times $F(t)F(-t)$
for an exponential polynomial $F$. This is the source of the parity
that eliminates even zeta values. The remaining bound comes from
counting repeated exponents. We give a direct proof of both inclusions.

\paragraph{Context.}
Broadhurst's integration-by-parts relations \cite{IBP}
give $\PP(W_n)\subseteq\Q[\zeta(r):r\ge2]$
\cite[Lemma~4]{Panzer}. Borinsky and Schnetz \cite[Example~87]{BoS}
evaluate a family of weighted wheels, also recorded in
\cite[Theorem~62]{BrS}. We recover these evaluations in
Section~\ref{sec:lower}. Brown \cite[Example~9.7]{Brown} describes a motivic route to the
wheel prediction via the cosmic Galois group. We work directly with
the real integrals. The proof uses no conjecture about the coaction
or the period map.
The separate conjecture on equality of periods and Hepp bounds
\cite[Conjecture~1.2]{Hepp} plays no role here.

\section{A cyclic factorization}\label{sec:cyclic}
The planar dual of a wheel is a wheel. The complement of a tree gives
a dual tree, so $\Psi$ is the sum of the products of the edges
\emph{in} the dual trees. Write $a_i$ for the dual rim variable joining
$i$ to $i+1$ and $b_i$ for the dual spoke at $i$, with indices modulo
$n$. Their indices in \eqref{int} are $A_i,B_i$, respectively. Each
variable $x$ occurs in $\Psi$ as $Ux+V$ with $U,V>0$ when the other
variables are positive. Fixing another edge and integrating in $x$
first shows that convergence requires
\begin{equation}\label{range}
 1\le A_i,B_i\le k-1,\qquad \sum_i(A_i+B_i)=nk .
\end{equation}
In particular $k\ge2$. We assume \eqref{range} throughout. Until
convergence has been decided we allow the value $+\infty$ in
equalities of nonnegative integrals.

By the matrix-tree theorem, $\Psi$ is the determinant of the matrix
of the quadratic form
\[
 \sum_i \bigl(a_i(X_{i+1}-X_i)^2+b_iX_i^2\bigr).
\]
Introduce $S_i>0$ and $0<y_i<1$ by
\begin{equation}\label{cyc}
 a_i=\frac{y_iS_{i+1}}{1-y_i},\qquad b_i=S_i-y_iS_{i+1},
 \qquad r_i=\frac{y_iS_{i+1}}{S_i},\qquad
 q=\prod_i y_i=\prod_i r_i .
\end{equation}
We restrict to $r_i<1$, precisely the condition $b_i>0$.

\begin{lemma}\label{bij}
The map $(y,S)\mapsto(a,b)$ is a diffeomorphism from this domain
onto the positive orthant. In these coordinates,
\begin{equation}\label{jac}
 \Psi=(1-q)^2\prod_i\frac{S_{i+1}}{1-y_i},\qquad
 \left|\det\frac{\partial(a,b)}{\partial(y,S)}\right|
 =(1-q^2)\prod_i\frac{S_{i+1}}{(1-y_i)^2}.
\end{equation}
\end{lemma}
\begin{proof}
Given $a,b$, solve the cyclic equations
\[
 S_i=b_i+\frac{a_iS_{i+1}}{a_i+S_{i+1}} .
\]
Every solution in the positive orthant lies in the box
$\prod_i[b_i,b_i+a_i]$. The right side maps that box into itself and
is a contraction in the sup norm, since each derivative
$a_i^2/(a_i+S_{i+1})^2$ is bounded there by a constant less than one.
The unique fixed point gives $y_i=a_i/(a_i+S_{i+1})$ and $r_i<1$.
The quadratic form becomes
$\sum_i S_{i+1}(X_{i+1}-y_iX_i)^2/(1-y_i)$.
The cyclic difference matrix has determinant $\pm(1-q)$.

For the Jacobian, first pass from $(y,S)$ to $(a,S)$, gaining the
product in \eqref{jac}. With $a$ fixed, the derivative of the vector $b$ with
respect to $S$ is the identity minus the cyclic shift with entries
$y_i^2$. Its determinant is $1-q^2>0$. This also proves smoothness
of the inverse.
\end{proof}

Choose integers $d_i$, unique up to a common shift, satisfying
\begin{equation}\label{di}
 d_i-d_{i-1}=A_i+B_i-k,\qquad d_0=d_n .
\end{equation}
Existence follows from \eqref{range}. Define
\[
 K(q)=\frac{1+q}{(1-q)^{2k-1}},\qquad
 \dd\mu=\dl q\prod_{i<n}\dl y_i\prod_{i<n}\dl r_i .
\]
Here and below measures use absolute values. In $\dd\mu$ the
coordinates $y_n,r_n$ are determined by the common product $q$.

\begin{lemma}\label{density}
On the domain $0<y_i,r_i<1$, $\prod_i y_i=\prod_i r_i=q$, we have
\begin{equation}\label{beta}
 I_\nu(W_n)=\int K(q)\prod_i
 y_i^{d_i}(1-y_i)^{k-A_i-1}
 r_i^{A_i-d_i}(1-r_i)^{B_i-1}\,\dd\mu .
\end{equation}
\end{lemma}
\begin{proof}
Start with the density in \eqref{int} using all $2n$ logarithmic
differentials before removing the common scale. Substitution of
\eqref{jac} gives
\[
 K(q)\prod_i
 y_i^{A_i}(1-y_i)^{k-A_i-1}(1-r_i)^{B_i-1}
 S_i^{B_i-k} S_{i+1}^{A_i}\,\dl y_i\,\dl S_i .
\]
Removing scale means contracting the volume form with the vector field
generating simultaneous dilation and taking absolute values on a section.
In logarithmic coordinates this just drops the scale differential.
The map \eqref{cyc} intertwines dilation of all $S_i$ with dilation
of all $a_i,b_i$, so we may take $S_1=1$ and omit $\dl S_1$.

Now $\prod_i S_i^{A_i+B_i-k}=\prod_i(S_i/S_{i+1})^{d_i}$ by
\eqref{di}, and $S_{i+1}/S_i=r_i/y_i$. This gives the powers in
\eqref{beta}. At fixed $y$, replacing $S_2,\ldots,S_n$ by
$r_1,\ldots,r_{n-1}$ is triangular with unit logarithmic Jacobian.
The ratios reconstruct all $S_i$ successively, and the product
constraint supplies the last ratio. Replacing $y_n$ by $q$ also
has unit logarithmic Jacobian.
\end{proof}

\section{Reflection of the two convolutions}\label{sec:reflection}
For a multiset $P$ of $L$ integers let $F_P$ be the convolution on
$[0,\infty)$ of the $L$ functions $t\mapsto e^{-pt}$, $p\in P$.
For large real $s$ its Laplace transform is
\begin{equation}\label{lap}
 \LT F_P(s)=\int_0^\infty e^{-st}F_P(t)\,\dd t
  =\prod_{p\in P}\frac1{s+p}
  =\sum_{p}\sum_{j=1}^{m_p}\frac{b_{p,j}}{(s+p)^j}.
\end{equation}
The last sum uses distinct $p$, with multiplicities $m_p$.
Inverting the partial fractions gives the entire extension
\begin{equation}\label{fp}
 F_P(t)=\sum_{p}\sum_{j=1}^{m_p}
       b_{p,j}\frac{t^{j-1}}{(j-1)!}\,e^{-pt},\qquad b_{p,j}\in\Q .
\end{equation}
These convolutions are continuous for $t>0$ and of exponential order,
so the Laplace transform determines them uniquely.

Use integer intervals, with multiplicity, to form the multiset
\begin{equation}\label{list}
 P=\bigsqcup_{i=1}^n [d_i,d_i+k-A_i-1]_{\Z},\quad
 L=\sum_i(k-A_i)=\sum_i B_i,\quad
 c=\prod_i (k-A_i-1)!\,(B_i-1)! .
\end{equation}
Normalize the $d_i$ so that $\min P=0$. Write $w=\max P$ for its width and
$m=\max_p m_p$. Each interval contributes at most one copy of a
given integer, so $m\le n$.

\begin{proposition}\label{refl}
With $F=F_P$, put $D(t)=(-1)^{L-1}F(t)F(-t)$. Then $D$ is even,
strictly positive for $t>0$, and
\begin{equation}\label{one}
 I_\nu(W_n)=c\int_0^\infty e^{-(k-1)t} K(e^{-t})D(t)\,\dd t .
\end{equation}
Convergence is equivalent to the two conditions
\begin{equation}\label{conv}
 L\ge k+1,\qquad w\le k-2 .
\end{equation}
\end{proposition}
\begin{proof}
Set $t=-\log q$ in \eqref{beta}. The numbers $-\log y_i$ are
positive and sum to $t$, as do the $-\log r_i$. The measure in
each group is Lebesgue measure in the first $n-1$ variables. Thus
the integral at fixed $t$, apart from $K(e^{-t})$, is a product of
two ordinary convolutions. The Laplace transform of each factor
in either convolution is a beta integral. For an integer $h\ge0$ and
$s+u>0$,
\[
 \int_0^\infty e^{-(s+u)v}(1-e^{-v})^h\,\dd v
  =\int_0^1 x^{s+u-1}(1-x)^h\,\dd x
  =\frac{h!}{\prod_{\ell=0}^{h}(s+u+\ell)} .
\]
The factorials give $c$. By \eqref{lap} the two convolutions
therefore have product $c F_P(t)F_{P'}(t)$, where the $r$ variables give
\[
 P'=\bigsqcup_i[A_i-d_i,A_i-d_i+B_i-1]_{\Z}
   =\bigsqcup_i[A_i-d_i,k-1-d_{i-1}]_{\Z}=k-1-P .
\]
Indeed the reflected intervals of $P$ start at $A_i-d_i$ and end
at $k-1-d_i$. The two lists of starting points agree, as do the
two lists of endpoints, up to cyclic permutation. This suffices
because the multiplicity at $u$ is the number of starts at or below
$u$ minus the number of ends strictly below $u$.

For $t>0$ the simplex formula for convolution reads
\begin{equation}\label{simplex}
 F_P(t)=t^{L-1}\int_{\substack{x_j>0\\ \sum_{j=1}^L x_j=1}}
         e^{-t\sum_j p_j x_j}\,\dd x_1\cdots\dd x_{L-1},
 \qquad P=\{p_1,\ldots,p_L\}.
\end{equation}
Both sides extend to entire functions. Replacing each $p_j$ by
$k-1-p_j$ yields
\[
 F_{P'}(t)=(-1)^{L-1}e^{-(k-1)t}F_P(-t).
\]
This proves \eqref{one} and positivity. In particular $F_P(-t)$
uses the entire extension in \eqref{simplex}.

At zero, $F_P(t)\sim t^{L-1}/(L-1)!$ and
$K(e^{-t})\sim 2t^{1-2k}$. The integrand has order $t^{2L-2k-1}$.
At infinity \eqref{fp} gives $D(t)$ asymptotic to a positive constant
times $e^{wt}t^{m_0+m_w-2}$. Indeed the highest partial fraction at
each extreme has nonzero coefficient
$b_{p,m_p}=\prod_{u\in P,\,u\ne p}(u-p)^{-1}$, counting repetitions.
This includes $w=0$ with the empty product equal to one.
As $K(e^{-t})\to1$, the second endpoint requires $w<k-1$.
Both tests are strict, giving \eqref{conv}.
\end{proof}

\paragraph{Example of the reflection.}
Take $k=4$, $A=(1,2,3)$, $B=(1,3,2)$. Equation \eqref{di} gives
$(d_1,d_2,d_3)=(0,1,2)$ after normalization. The intervals are
\[
 \begin{array}{rcl}
  P  &=& [0,2]_{\Z}\sqcup[1,2]_{\Z}\sqcup[2,2]_{\Z},\\
  P' &=& [1,1]_{\Z}\sqcup[1,3]_{\Z}\sqcup[1,2]_{\Z}.
 \end{array}
\]
The multiplicities of $0,1,2,3$ are $(1,2,3,0)$ and $(0,3,2,1)$.
Reflection works on the multisets even though the intervals with the
same index have different lengths. Here $L=6$, $w=2$ and $m=3$.

\section{The odd rational function}\label{sec:odd}
Assume \eqref{conv}. The kernel in \eqref{one} has a useful expansion
with nonnegative coefficients. Put
\begin{equation}\label{H}
 H_k(z)=\frac{2z^2}{(2k-2)!}\prod_{\ell=1}^{k-2}(z^2-\ell^2).
\end{equation}
For $0<q<1$ we have
\begin{equation}\label{expansion}
 q^{k-1}K(q)=\sum_{a=k-1}^{\infty}H_k(a)q^a .
\end{equation}
Indeed the coefficient of $q^a$ is
$\binom{a+k-1}{2k-2}+\binom{a+k-2}{2k-2}$, which factors as
\eqref{H}. By positivity we can integrate the series term by term
before expanding $D$ into its signed summands. Each resulting Laplace
integral converges since $a\ge k-1>w$. Thus
\begin{equation}\label{sum}
 I_\nu(W_n)=\sum_{a=k-1}^{\infty} R(a),\qquad
 R(z)=cH_k(z)\int_0^\infty e^{-zt}D(t)\,\dd t\quad(z>w).
\end{equation}

\begin{lemma}\label{poles}
The function $R$ extends to an odd rational function over $\Q$.
It is $O(z^{-3})$ at infinity. Its only possible poles are integers
in $[-w,w]$, of order at most $2m-2$.
\end{lemma}
\begin{proof}
By \eqref{fp}, $D$ is a rational linear combination of
$t^j e^{-ut}$ with $|u|\le w$ integral and $0\le j\le 2m-2$.
The Laplace transform sends such a term to $j!/(z+u)^{j+1}$.
Replacing $t$ by $-t$ in the term therefore sends its transform
$T(z)$ to $-T(-z)$ as a rational function. Evenness of $D$ makes
its transform odd. The factor $H_k$ is even and vanishes at every
possible pole by \eqref{conv}, reducing the order by at least one.

To check decay, the Laurent coefficient of $z^{-j-1}$ in the
transform of $D$ is $D^{(j)}(0)$, as is seen by expanding the
transform of each exponential monomial. By \eqref{simplex}, $D$
vanishes to order $2L-2$ at zero. Multiplication by $H_k$ gives
$R(z)=O(z^{2k-2L-1})$, as required.
\end{proof}

Write $R(z)=\sum_{u,r} c_{u,r}(z+u)^{-r}$ and
$h_r(N)=\sum_{j=1}^{N}j^{-r}$, with $h_r(0)=0$.
The partial fractions are finite, with $|u|\le w$ and
$1\le r\le 2m-2$. In fact $m\ge2$, since $L\ge k+1$ entries lie in
$[0,k-2]_{\Z}$. The following formula proves the upper inclusion
in Theorem~\ref{main} since $m\le n$.
\begin{proposition}\label{value}
Every convergent integral \eqref{int} is given by
\begin{equation}\label{eval}
 I_\nu(W_n)=
 -\sum_{u,r}c_{u,r}\,h_r(k-2+u)
 +\sum_{\substack{3\le r\le 2m-3\\ r\ {\rm odd}}}
 \left(\sum_u c_{u,r}\right)\zeta(r).
\end{equation}
In particular, if $m=2$ the integral is rational.
\end{proposition}
\begin{proof}
Oddness gives $c_{-u,r}=(-1)^{r+1}c_{u,r}$. Hence the coefficient
sum is zero for each even $r$. Also $\sum_u c_{u,1}=0$ by decay.
Sum \eqref{sum} first up to an integer $N$. The contribution from
$(z+u)^{-r}$ is $h_r(N+u)-h_r(k-2+u)$, with $k-2+u\ge0$.
For $r=1$, subtract $h_1(N)$ from each upper endpoint before taking
the limit. The subtractions cancel and each difference tends to zero.
For $r>1$ the upper endpoints tend to $\zeta(r)$. This proves
\eqref{eval} without assigning a value to a divergent series.\qedhere
\end{proof}

\section{Recovering the generators}\label{sec:lower}
We exhibit $n-1$ convergent integrals on $W_n$ that span the right
side of Theorem~\ref{main}. This also makes the reverse inclusion
independent of any graph reduction theorem.

\paragraph{Odd zeta values.}
For each $2\le k\le n-1$ take $A_i=k-1$ and $B_i=1$ for every $i$.
Then $P$ consists of $n$ zeros and $c=1$. Condition \eqref{conv}
holds, and $F(t)=t^{n-1}/(n-1)!$. Formula \eqref{sum} gives
\begin{align}
 I_\nu(W_n)
 &=\binom{2n-2}{n-1}\sum_{a=k-1}^{\infty}
       \frac{H_k(a)}{a^{2n-1}}\notag\\
 &=\binom{2n-2}{n-1}
   \sum_{j=1}^{k-1} [z^{2j}]H_k(z)\,\zeta(2n-1-2j) .\label{tri}
\end{align}
Here $[z^r]$ denotes coefficient extraction. We lowered the summation
limit to $1$ before expanding $H_k$, since it vanishes at
$1,\ldots,k-2$. The leading coefficient $2/(2k-2)!$ is nonzero.
Thus \eqref{tri} is triangular, starting at $\zeta(2n-3)$ when $k=2$
and ending at $\zeta(3)$ when $k=n-1$. This includes $n=3$.
In the notation of \cite[Definition~61 and Theorem~62]{BrS} one
takes $\lambda=k-1$ and multiplies \eqref{tri} by
$(k-1)!/((k-2)!)^n$ to obtain the normalized weighted period.

\paragraph{The rational generator.}
Take $k=n$ and, in the dual edge order of Section~\ref{sec:cyclic},
\begin{equation}\label{ratfamily}
 A=(1,n-1,\ldots,n-1),\qquad B=(1,1,2,\ldots,2).
\end{equation}
Then $d_1=0$ and $d_i=i-2$ for $2\le i\le n$. The first interval
in \eqref{list} is $[0,n-2]_{\Z}$ and the remaining intervals are
its successive singletons. Thus each integer occurs twice,
$L=2n-2$ and $w=n-2$. The integral converges by \eqref{conv} and
is rational by Proposition~\ref{value}. Its strict positivity puts
$1$ in the rational span. This completes the proof of
Theorem~\ref{main}.\hfill$\square$

\section{Two explicit evaluations}\label{sec:examples}

\paragraph{Cancellation in dimension six.}
For $n=k=3$, take $A=(1,2,2)$ and $B=(2,1,1)$. We have $c=1$,
$P=\{0,0,0,1\}$ and $F(t)=1-t+t^2/2-e^{-t}$. Substitution in
\eqref{sum} gives
\[
 R(z)=\frac{1}{2z^3}
 +\frac16\left(\frac1{(z-1)^2}-\frac1{(z+1)^2}\right)
 +\frac14\left(\frac1{z-1}+\frac1{z+1}-\frac2z\right).
\]
Summing from $z=2$ gives $(\zeta(3)-1)/2+5/24+1/8
=\zeta(3)/2-1/6$. The second-order poles contribute a rational
boundary term. This agrees with the corresponding entry of
\cite[Table~1]{Panzer} up to relabeling.

\begin{proposition}\label{closed}
For the indices \eqref{ratfamily}, set $h=n-2$. Then
\[
 I_\nu(W_n)=\frac{1}{h(h+1)(h!)^3}.
\]
\end{proposition}
\begin{proof}
Here $c=h!$ and $P$ consists of two copies of $0,\ldots,h$.
One copy gives the convolution $(1-e^{-t})^h/h!$ by the beta integral.
Convolving two copies and substituting $u=e^{-v}$ in the convolution
variable gives, with $q=e^{-t}$,
\[
 F(t)=\frac{1}{(h!)^2}\int_q^1(1-u)^h(1-q/u)^h\,\frac{\dd u}{u}.
\]
Reflection of $P$ about $h/2$ preserves $P$, so
$F(t)=(-1)^{L-1}e^{-ht}F(-t)$. Set $x=1-q$ and
$v(x)=x^{-h}F(-\log(1-x))$. Since $e^{-t}\dd t=\dd x$, formula \eqref{one} reduces to
\begin{equation}\label{energy}
 \frac{I_\nu(W_n)}{h!}=\int_0^1 \frac{2-x}{x^3}\,v(x)^2\,\dd x .
\end{equation}
In the integral for $F$ put $u=1-xy$ and expand the denominator.
For $0<x<1$, the beta integral gives
\[
 v(x)=\frac{x^{h+1}}{(h!)^2}\int_0^1
 \frac{y^h(1-y)^h}{(1-xy)^{h+1}}\,\dd y
 =\sum_{j=0}^\infty
 \frac{((h+j)!)^2}{(h!)^2j!(2h+j+1)!}\,x^{h+1+j}.
\]
Consecutive coefficients have ratio $(h+j)^2/(j(2h+j+1))$ for
$j\ge1$. Comparing coefficients gives
$((1-x)v')'=h(h+1)v/x^2$. Consequently
\[
 \frac{\dd}{\dd x}
 \left(((1-x)v')^2-h(h+1)\frac{1-x}{x^2}v^2\right)
 =h(h+1)\frac{2-x}{x^3}v^2 .
\]
The expression in parentheses tends to zero at $x=0$ by the series.
At $x=1$ use \eqref{lap}--\eqref{fp}. The double pole at zero gives
$F(t)=t/(h!)^2+C+O((1+t)e^{-t})$, and the derivative of the
remainder satisfies the same bound by \eqref{fp}. Hence
$(1-x)v'\to 1/(h!)^2$ and $(1-x)v^2\to0$ as $x\to1$.
The boundary difference is $1/(h!)^4$. Dividing by $h(h+1)$
and multiplying by $h!$ proves the formula.
\end{proof}

\paragraph{Checks.}
The optional script \texttt{anc/verify\_wheels.py} implements \eqref{eval}
over $\Q$. It checks \cite[Table~1]{Panzer} and both families in
Section~\ref{sec:lower} through $n=13$.

\paragraph{Provenance.}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex were used to develop the arguments, generate the text, revise the proof and run the checks.

\end{document}